\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs,microtype,enumitem,xcolor}
\definecolor{ink}{HTML}{164366}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={How many unknown alphabet sizes make causal identification undecidable?},
 pdfauthor={Ryan Saklad}}
\setlist{itemsep=2pt,topsep=5pt}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pa}{\operatorname{pa}}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lo}{\operatorname{lo}}
\newcommand{\hi}{\operatorname{hi}}
\newcommand{\src}{\mathsf{s}}
\newcommand{\rst}{\mathsf{r}}
\newcommand{\arc}{\mathsf{a}}
\newcommand{\ret}{\mathsf{d}}
\newcommand{\refslot}{\mathsf{e}}
\newcommand{\coRE}{\textup{co-c.e.}}
\newcommand{\bigvar}{\mathcal B}
\newcommand{\st}{\mathcal S}

\newcommand{\Lef}{\mathcal L}
\newcommand{\Rig}{\mathcal R}
\title{\vspace{-1.7em}How many unknown alphabet sizes make\\causal identification undecidable?}
\author{Ryan Saklad}
\date{December 2026\vspace{-.7em}}
\begin{document}
\maketitle
\begin{abstract}
Suppose each of several studies reports an exact marginal of one positive
discrete causal model. Given the graph and the measurement design, do
the studies determine a target at every finite alphabet size?
With one unspecified size and all other variables binary, the question
is decidable. A finite test still works for many unspecified sizes,
provided each relevant family contains at most one unspecified variable
with a relevant child. The proof compresses a pair of models using common
weights. With two unspecified sizes, determination is complete for the
sets with computably enumerable complement. This already holds with
at most two parents per variable and a single binary child of the two
roots, or with an arrow between the two variables and no common child.
The target can be the sign of one randomized treatment effect. We
encode integer multiplication by the balance of a signed flow whose
coefficients are recovered from marginal equalities. Finally, a positive
gap between two tolerances for the study distances restores decidability
for arbitrary graphs with two unspecified sizes. The threshold for the
target distance stays exact.
\end{abstract}

\section{What can be decided before the data arrive?}\label{sec:start}
Can a treatment work in opposite ways in two groups if a study finds
no overall association with the response? Let $V$ label the group,
$X$ the treatment, $M$ an intermediate outcome, and $Y$ the response.
Suppose the available tables are those of $(V,X,M)$, $(V,M,Y)$ and
$(X,Y)$. Under the graph $V\to X\to M\to Y$ with $V\to Y$ and strict
positivity, the first two tables already give
\[
              p(v,x,y)=\sum_m p(v,x,m)\,\frac{p(v,m,y)}{p(v,m)} .
\]
The calculation works for any finite number of levels of $M$.

If we add $X\to Y$, even the third study need not suffice. For a
confounded example let $V,X,M$ be bits with
\[
 \Pr(V=1)=1/3,\quad
 \Pr(X=v\mid V=v)=2/3,\quad
 \Pr(M=x\mid X=x)=2/3.
\]
Write $w(v,x,m)$ for their joint probabilities. In model $s\in\{-1,1\}$
set
\[
 \Pr_s(Y=1\mid v,x,m)
   =\tfrac12+s(-1)^{v+x}\frac{1+m}{400\,w(v,x,m)} .
\]
All entries are strictly between zero and one since $w\ge1/27$.
In the joint table the signed perturbation cancels on summing over
$x$ or over $v$. In particular $\Pr_s(Y=1\mid x)=1/2$. Within
group $v$, setting $X=x$ instead gives
\[
 \Pr_s(Y=1\mid v,\mathrm{do}(X=x))
 =\tfrac12+s(-1)^{v+x}\frac{3}{400\,\Pr(V=v,X=x)}.
\]
Both group effects therefore reverse sign across the two models.
The missing direction is the classical alternating move on a
two-by-two table. The chain example adapts the alternating perturbation
of Jung~\cite[\S3]{jungsmall} to stratified groups. For a related parity
example in which all pairs agree, see~\cite{whichstep}.

We ask for an algorithm that answers questions of this kind from the graph
and the lists of measurements alone. A positive answer must be valid for
all admissible alphabet sizes. A negative answer needs just one pair of
models at a common size. If all sizes are given, the existence of a pair
is a finite system of polynomial conditions over the reals. This gives a
decision procedure by Tarski's theorem~\cite{tarski}; see Geiger and
Meek~\cite{geigermeek} for quantifier elimination in discrete graphical
models. The issue is whether
one can compute how far to search when some sizes are left open.

Two negative answers to the unrestricted question are known.
Toy \cite{toy1,toy2} obtains undecidability for partial-scope causal
identification through tensor networks and Slofstra's theorem
\cite{slofstra}. Blaschke \cite{blaschke} proves undecidability for
causal data fusion even for the direction of a binary treatment effect,
and gives a construction with only four sizes left open. These results
make the following distinction important. An unbounded family of
probability tables might require many unbounded indices, or just one.
Here the dividing line is two.

\paragraph{The model.}
The input specifies a finite directed acyclic graph on $n$ observed
variables, the vertices with unspecified alphabet size, the studies and
a target. The alphabet of $v$ is $[k_v]=\{1,\dots,k_v\}$ with $k_v\ge2$.
A specified alphabet is binary unless stated otherwise. Binary variables
will also be labelled by $0,1$ or by signs. In a model $p$, each vertex
has a strictly positive stochastic row for each assignment of its parents.
The joint law and its version after setting $J$ to $a$ are
\begin{equation}\label{eq:model}
 p(x)=\prod_v p_v(x_v\mid x_{\pa(v)}),\qquad
 p^{J,a}(x)=\ind_{\{x_J=a\}}\prod_{v\notin J}p_v(x_v\mid x_{\pa(v)}).
\end{equation}
There is one population throughout. A passive study reports the marginal
on a set $S$. More generally a study can set $J$ and report the marginal
on $S$ after setting it. For each $j\in J$ the design either names a level
or asks for every level. The report contains the tables for all requested
assignments. The target may have the same form. We consider only sizes
at which all named levels exist.

Write $R(p)$ for a report, $\st$ for the list of study reports, and
$Q(p)$ for the target. The design \emph{determines} the target if
\begin{equation}\label{eq:det}
 \text{for every admissible $k$ and every $p,q$ at $k$,}\qquad
 \left[\ \forall R\in\st,\ R(p)=R(q)\ \right]\ \Longrightarrow\ Q(p)=Q(q).
\end{equation}
The input gives no numerical reports. Uniqueness at a particular set
of observed tables is a different question. A variable may occur in
one study and be omitted in another. In our negative results every
variable occurs in some study.

\paragraph{One effect.}
For a binary root $T$ and binary response $Y_0$ we also consider
\[
     \theta(p)=p^{\{T\},1}(Y_0=1)-p^{\{T\},0}(Y_0=1)
\]
and its sign, with zero a separate answer. We will specify whether the
root is required to be fair. All decision problems below use real row
probabilities unless explicitly restricted to rationals.

\paragraph{Which sizes interact?}
Call a vertex \emph{relevant} if it is reported by a study or the
target, or is an ancestor of such a vertex in the original graph. For
the effect, count $T,Y_0$ as reported. Let $\bigvar$ consist of those
vertices of unspecified size having at least one relevant child.
A family consists of a vertex and its parents. Our sufficient condition is
\begin{equation}\label{eq:sep}
          |(\{v\}\cup\pa(v))\cap\bigvar|\le1
          \qquad\text{for each relevant $v$.}
\end{equation}
Thus a variable of unspecified size that only occurs at the end of
relevant paths plays a different role from an intermediate variable.
For example a common child of two roots creates no obstruction in
\eqref{eq:sep} if neither it nor any descendant is reported.

\begin{theorem}[Finite test]\label{thm:finite}
Let $s$ count the distinct sets $J$ intervened on in the studies and
target, including the empty set. Let $r$ be the largest named level,
or zero if none is named. Under \eqref{eq:sep}, failure of determination
of a target report has a witness at sizes at most
\begin{equation}\label{eq:cut}
               r+2s(r+2)^{n-|\bigvar|}.
\end{equation}
When $r=0$ all vertices outside $\bigvar$ can be binary.
Consequently determination is decidable under \eqref{eq:sep}, in
particular with at most one unspecified size.
\end{theorem}

\begin{corollary}\label{cor:effect}
Under \eqref{eq:sep}, for passive studies and a binary root treatment,
the test up to $2^{n-|\bigvar|+1}$ decides determination of the value
or sign of the effect on a binary response. This holds with or without
requiring a fair treatment.
\end{corollary}

A set is computably enumerable if an algorithm can list its members.
Completeness below is for computable many-one reductions. The
number of vertices and the number of studies are allowed to grow.

\begin{theorem}[Two unspecified sizes]\label{thm:two}
Suppose every variable occurs in a study, all studies are passive, all
variables except $X,Y$ are binary, and each vertex has at most two
parents. Consider each of the following classes separately.
\begin{enumerate}[label=(\roman*)]
\item $X,Y$ are roots and have exactly one common child.
\item $X$ is a root, $X$ and one binary variable are the parents of $Y$,
and $X,Y$ have no common child.
\end{enumerate}
Determination of a marginal on binary variables is \coRE-complete
on each class. So are determination of $\theta$ and of $\sgn\theta$,
even when $T$ has just one child and no study reports $T$ with $Y_0$.
The effect statements hold both with and without a fairness requirement.
The negative instances in the reduction admit fair models with
strictly opposite effects.

On each of these classes and for each of these questions there is no
computable sufficient bound on the sizes to test and no sound and
complete computable checker of finite proofs of determination.
\end{theorem}

\begin{theorem}[Rational probabilities]\label{thm:rational}
For two unspecified roots with a unique common child, allowing
unrestricted indegree, the same completeness and impossibility results
hold for determination of a marginal on binary variables when only
rational models are considered.
\end{theorem}

The one-versus-two boundary concerns \emph{real} models.
Theorem~\ref{thm:rational} shows that the same hard instances
already have rational witnesses. Determination restricted to rational
models with \emph{all} alphabets fixed is a separate Diophantine
problem, outside the scope of this paper.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[vertex/.style={draw=ink,circle,minimum size=6.8mm,inner sep=0pt},
 open/.style={vertex,fill=ink!10},edge/.style={-{Stealth[length=2mm]},semithick,ink}]
 \node[open] (X1) at (0,0) {$X$};
 \node[open] (Y1) at (3,0) {$Y$};
 \node[vertex] (J1) at (1.5,-1.1) {$J$};
 \draw[edge] (X1) -- (J1);
 \draw[edge] (Y1) -- (J1);
 \node at (1.5,-1.95) {\small (i) Two roots};
 \begin{scope}[xshift=6cm]
 \node[open] (X2) at (0,0) {$X$};
 \node[open] (Y2) at (3,0) {$Y$};
 \node[vertex] (J2) at (1.5,-1.1) {$J$};
 \draw[edge] (X2) -- (J2);
 \draw[edge] (X2) -- (Y2);
 \draw[edge] (J2) -- (Y2);
 \node at (1.5,-1.95) {\small (ii) Adjacent variables};
 \end{scope}
\end{tikzpicture}
\caption{The two local configurations in Theorem~\ref{thm:two}.
Only $X,Y$ have unspecified sizes. Reversing $Y\to J$ and adding
$X\to Y$ lets the second configuration reproduce every positive
joint law of the first. The reductions include further binary vertices.}
\label{fig:graphs}
\end{figure}

Theorem~\ref{thm:two} concerns a class of designs. For instance, an
individual design in either class is easily settled if the studies
already include the target. The unbounded alphabet sizes also occur in
the reports, so latent-variable cardinality bounds alone do not give
an algorithm. Section~\ref{sec:hidden} gives a case in which hidden
parents can be included.

\paragraph{Exact agreement versus a gap in study tolerances.}
For a second question let $d_R$ be total variation between two
reported distributions and consider the implication
\[
         \forall R\in\st,\ d_R\le\delta_R
               \quad\Longrightarrow\quad d_Q\le\Delta.
\]
An algorithm can distinguish failure at $\delta_R$ from validity at
$\delta_R+\varepsilon$ for every positive rational $\varepsilon$,
even with two unspecified sizes on an arbitrary graph. The threshold
$\Delta$ is identical on the two sides. Here $Q$ is a distribution,
the same intervention is used when comparing a given report, and only
specified variables may be set. Section~\ref{sec:promise} gives the
precise statement and two larger decidable classes. This promise
distinguishes exact identification from what can be decided when the
studies need only agree to a prescribed accuracy.

\subsection{How the boundary relates to previous results}\label{sec:prior}

\paragraph{Partial reports.}
Identification from a fully observed interventional distribution
has an extensive graphical theory
\cite{tianpearl,leecorrea,kivva2022}. The scopes matter. A study can
omit a variable even though that variable appears in other studies.
Lee and Shpitser \cite{leeshpitser} treat arbitrary interventional
inputs, including ancestral margins. Lee and Bareinboim
\cite[\S5]{leebare} conjectured completeness of a procedure for partial
observability. They later gave a counterexample
\cite[Proposition~1]{leematrix} to that procedure and to specific
criteria of \cite{leeshpitser}. Kivva, Novik and Kiyavash
\cite[Theorems~2--3]{kivva2026} separate identification from the
existence of a single rational expression and from derivability in their
formalization of the do-calculus. An algorithm deciding a yes-or-no
question could still exist in the absence of such an expression.
Jung \cite[Proposition~1]{jungpair} gives an explicit binary pair
in the four-vertex example of \cite{kivva2026}. The pair disagrees
on a conditional distribution while agreeing on the target.
His small-graph classification \cite[\S3]{jungsmall} concerns
observational marginals in positive graphical Markov models.

\paragraph{The all-sizes problem.}
Toy \cite[Theorem~4.5 and Corollary~4.6]{toy1} gives a fixed-domain
procedure using a latent size bound. He also analyzes special classes
with all sizes free \cite[Theorem~13.7]{toy1}. The three-hub construction
of \cite[Theorem~9.7 and Corollary~9.8]{toy2} already precludes a general
algorithm, a computable dimension cutoff and a complete effective proof
system. Its three cycle indices are of particular interest here.
One can read the binary selector indices in its separating construction
as fixed-size inputs. In passing to probabilities, a binary index and
an independent sign can be implemented by two bits, reported or hidden
together. The reverse argument permits the resulting four-state product
laws as a subclass of the unrestricted laws. This suggests a three-size
precursor for a table target from Toy's construction. We do not use
a three-size theorem as a premise.

Blaschke \cite[Theorem~1 and \S3]{blaschke} treats the risk
in one arm, both arm risks, their difference and which treatment to
choose. He obtains indegree at most three and outdegree at most two
with binary nonroots. Separately, the paragraph after his Corollary~3
allows all but four variables to be binary. His extension with growing
intermediate alphabets yields a risk gap greater than $1/2$ under exact
study agreement. Our reduction allows very small gaps, and places no
bound on outdegree. It simultaneously uses just two unspecified sizes
and indegree at most two. We discuss below how the signed array
construction and the reduction to one treatment relate to
Toy~\cite{toy1} and Blaschke~\cite{blaschke}.

\paragraph{What is being counted.}
In work on conditional independence, Li \cite[Corollary~5]{libinary}
fixes one alphabet while allowing the others to vary, and
\cite[Theorem~3]{lici} gives general undecidability. In network coding
one free size parameter can occur at many indices
\cite[Theorem~1]{linetwork}. Here we count vertices. Li's two-graph
theorem \cite[Theorem~2]{litwo} concerns \emph{one} distribution
satisfying two graph factorizations. In \eqref{eq:det} there are
two distributions on a common graph, related by measurement equalities.
A related study \cite[Theorems~4.1 and 5.1]{sun} examines the role of a support
bound in hierarchical models with deterministic marginal constraints.
Its infinite-support obstruction and the quantifier over arbitrarily
large \emph{finite} alphabets here involve different model classes.

\paragraph{Proof strategy.}
An unreported value can be summed out. A reported value creates one
cell for each of its levels, so even the number of equality constraints
can grow. Under \eqref{eq:sep} we can preserve these equalities while
rescaling corresponding cells of the two models by the same amount.
With two interacting indices, equality of reported cells can instead
impose a conservation law. Signed coefficients extracted from that law
can move along powers of an unknown base. The endpoint must lie at an
integer power, and two movements synchronized by the same coefficients
force multiplication of the exponents.

\section{Common weights for two models}\label{sec:finite}

The following form of conic Carath\'eodory elimination
\cite{caratheodory} keeps a designated level. The shared rescaling in
the proof of Theorem~\ref{thm:finite} is closely related to the
simultaneous compression of a bounded-round protocol and its simulators
\cite[Lemma~3.1 and Theorem~3.2]{zyskind}. In that problem the number of
rounds matters as well \cite[Theorem~1.1]{zyskindfinite}. Here there are
two models and several interventions. Reweighting each model on its
own can lose agreement on a reported variable. We prove
Theorem~\ref{thm:finite} by a paired rescaling argument with a
designated level and a common set of weights across experimental
regimes.

\begin{lemma}[Keeping one level]\label{lem:cone}
For finitely many vectors $f_t\in(0,\infty)^d$, with $d\ge1$ and a
chosen index $a$, there are $w_t\ge0$ such that
\[
     \sum_t w_t f_t=\sum_t f_t,\qquad
     w_a\ge1,\qquad |\{t:w_t>0\}|\le d .
\]
\end{lemma}
\begin{proof}
Start at $w_t=1$. With more than $d$ positive weights there is a nonzero
linear dependence $c$ on their support. Its coefficients have both signs.
Orient it so that $c_a\le0$, extending by zero off the support. Subtract
$c\min_{c_t>0}w_t/c_t$ from $w$. Some positive weight disappears, none
becomes negative and the chosen one never decreases. Repeat.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Fix a violating pair and one differing target cell, including any
requested assignment. Delete arrows into irrelevant vertices. In
\eqref{eq:model} their factors sum out in reverse topological order
without changing any report, even if some of these vertices are set.
They may be assigned arbitrary positive rows at the new sizes. Every
unspecified vertex outside $\bigvar$ is now a sink.

\paragraph{Represent interventions by ordinary marginals.}
For each of the $s$ sets $J$ consider a version of each model in which
we replace the conditional tables at vertices of $J$ by fresh,
mutually independent uniform assignments. Descendants still use
their own conditional tables unless they too are in $J$. The probability of a consistent cell on $J\cup S$ is
the probability of the assigned values times the corresponding study
cell. Only the cells satisfying the named levels are compared.
This transformation keeps the two original models as the case $J=\varnothing$.

\paragraph{Reduce the sinks.}
At an unspecified sink $v$ keep the first $\min(r,k_v)$ levels separate.
Among the remaining levels keep the one in the chosen target cell alone
if it occurs there, and merge the rest. With no designated remaining
level use any partition of the remainder into at most two classes,
keeping at least two levels overall. The first levels keep their numbers.
Apply this to all $2s$ models. These operations sum rows, preserve all
required equalities, and keep the target difference. A randomized sink
in $J$ retains a common positive law in the two models. The assignment
$z$ off $\bigvar$ now takes at most $D=(r+2)^{n-|\bigvar|}$ values.

\paragraph{Reduce the other alphabets.}
For model $b$ among these $2s$ versions group together all factors whose
family contains $X\in\bigvar$, using the graph before the randomizations.
They are the row for $X$ and the rows of its children. By
\eqref{eq:sep} the groups are disjoint and the product has the form
\begin{equation}\label{eq:group}
             p_b(x)=h_b(z)\prod_{X\in\bigvar} f^b_X(x_X,z).
\end{equation}
At $X$ leave the first $\min(r,k_X)$ levels at weight one. If any levels
remain, apply Lemma~\ref{lem:cone} to their vectors
$(f^b_X(t,z))_{b,z}$ of dimension at most $2sD$. Choose the designated
level of the violating cell if in this remainder, and any level
otherwise. The same weights work for every $b$. Remove levels of zero
weight, multiply the row at $X$ by $w_X(t)$ at each surviving level,
and restrict downstream rows to the surviving parent settings.

These rows are normalized. For fixed $b,X$ sum the preserved identity
$\sum_t w_X(t) f_X^b(t,z)=\sum_t f_X^b(t,z)$ over the children of $X$
in reverse topological order. Even if one child causes another, each
child row sums to one when it is reached. No child is a parent of $X$.
The remaining equality is precisely the normalization of the new row
of $X$ at each parent setting. If a single level survives, split it into
two equally weighted copies, with identical downstream rows. This case
can occur only when $r=0$. There are at most $r+2sD$ levels.

\paragraph{Read the reports.}
For fixed $z$, summing \eqref{eq:group} over any unreported $X$ gives
the old sum. Each reported $X$ contributes its common weight, independent
of $z$, which can be taken outside the final marginalization over
bounded variables. For split levels use the corresponding fraction of
the weight. Thus both probabilities of a retained cell acquire the same
positive multiplier. The designated cell survives.

Every randomized variable in a given $J$ still has a common positive law
independent of its parents. All other rows are exactly those of the two
compressed original models. Dividing by the new probability of the
assignment recovers the intended interventional comparisons. The new
sizes may be relabelled while keeping all named levels fixed.

Finally, at each size the two lists of row entries, strict positivity,
normalizations, equalities of reported cells and a differing target cell
give a finite existential formula over the reals. Apply real quantifier
elimination \cite{tarski} at the finitely many sizes in \eqref{eq:cut}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:effect}]
Both $T$ and $Y_0$ are relevant and have specified sizes. Summing over
the reweighted variables as above therefore preserves the passive joint
law of $(T,Y_0)$ in each model. The root remains positive and, if
required, fair.
For a root treatment, \eqref{eq:model} gives
$p^{\{T\},a}(Y_0=1)=p(T=a,Y_0=1)/p(T=a)$, so both effects are preserved.
Both equality and equality of signs can be tested by polynomial conditions.
\end{proof}

\section{How marginal reports compare products}\label{sec:comparisons}

For the lower bound, the input may choose a graph and which variables
a study observes. It cannot force any numerical probability. In
particular, exhibiting two carefully tuned models is only half of a
reduction. We need to know what \emph{every} disagreement on the target
would imply. This section gives a way to impose product identities by choosing
reports; the next two sections combine these slot comparisons with
address variables to encode integer multiplication in two unspecified
alphabets.

\paragraph{Coordinates and local functions.}
Let $u$ denote the values of some coordinate vertices with a given
acyclic graph among them. At each of $m\ge2$ sites $v$, choose the
coordinates on which that site may depend. For a finite nonempty
label set $\Omega$, consider functions $F_v(L,u)$ indexed by
$L\subseteq\Omega$ which read only those coordinates. They may have
either sign. A comparison specifies a set $H$ of coordinates to average
out and one mask $J_v\subseteq\Omega$ at each site. With $\E_H$ denoting
conditional expectation given all coordinates outside $H$, it requires
\begin{equation}\label{eq:comparison}
     \E_H \prod_v F_v(L_v,u)
       =\E_H\prod_v F_v(L_v\cup J_v,u)
       \qquad (L_v\cap J_v=\varnothing\ \text{for every }v).
\end{equation}
Thus one comparison requires all indicated identities at every value
of the retained coordinates. In the \emph{goal} every mask is $\Omega$
and every coordinate is averaged out.

\paragraph{Graph and reports.}
Use signs for binary variables. Add independent root signs $S_v$ and
$B_{v\omega0},B_{v\omega1}$ for $v$ and $\omega\in\Omega$, independent
also of the coordinates. Add the following binary sinks.
\[
\begin{array}{ll}
\toprule
\text{Sink} & \text{Parents}\\
\midrule
D_{v\omega} & B_{v\omega0},B_{v\omega1}\\
A_v & S_v,\ \text{all $B$ at $v$, and the coordinates allowed at $v$}\\
C & S_1,\dots,S_m\\
\bottomrule
\end{array}
\]
We call $D_{v\omega}$ a tag. A calibration report contains all variables
except the tags. For each required comparison include the following.
\begin{itemize}
\item The main report contains $C$, all $A_v$, and the coordinates
outside $H$. For $\omega\in J_v$ it includes the tag $D_{v\omega}$.
For every other $\omega$ it includes both coins $B_{v\omega0},B_{v\omega1}$.
\item For each $w$ include a side report. Start with the main report,
omit $A_w$ and the tags and coins at $w$, and include every coordinate.
\end{itemize}
None of these main or side reports contains the $S_v$. Include
\emph{only} the side reports for the goal. The missing main report
of the goal, denoted by $O$, is the target. All vertices occur in
studies, since there are at least two sites.

\begin{lemma}[Product comparisons]\label{lem:comparison}
The studies fail to determine $O$ at the given sizes if and only if
there is a positive coordinate law respecting its graph and functions
$F_v$ satisfying the required comparisons and violating the goal.
For any subfield of $\R$ the equivalence holds with all probabilities
and functions in that field. Allowing every earlier coordinate to be a
parent permits every positive coordinate law.
\end{lemma}

Auxiliary signs which remove lower order terms also occur in Toy's
causal realization of tensor contractions \cite{toy1} and in
Blaschke's treatment construction \cite[\S3]{blaschke}. In this lemma
the choice between showing two coins and showing their tag lets us
compare distinct entries in a product. The side reports will isolate
the product even for models that use none of the intended signs as
fair coins.

\begin{proof}
We begin with extraction. Take an arbitrary pair of models and fix a
differing cell of $O$. Calibration and positivity determine every
nontag row, since the tags are sinks. Let $c(S)$ be the common
conditional probability of the chosen value of $C$. For a fixed
$u,S_v=s$, define
\[
 G_v(s,L,u)=\E_{B_v}\left[
  p(A_v=a_v\mid s,B_v,u)
  \prod_{\omega\in\Omega}p_{\ind_{\{\omega\in L\}}}
       (D_{v\omega}=d_{v\omega}\mid B_{v\omega0},B_{v\omega1})\right].
\]
Here $B_v$ denotes all the coins at $v$, the two models are numbered
$0,1$, and $a_v,d_{v\omega}$ are from the chosen cell. Define
\[
 \bar G_v(L,u)=\E_{S_v}G_v(S_v,L,u),\qquad
 F_v(L,u)=G_v(+1,L,u)-G_v(-1,L,u).
\]
These functions use only the permitted coordinates.

Take any tuple $L_v$ disjoint from the masks. In the main report fix
the chosen values of $C,A_v$ and the reported tags. For each unmasked
label multiply by the chance of the chosen tag given its two reported
coins, using the row of model $\ind_{\{\omega\in L_v\}}$ on
\emph{both} sides. Sum over the reported coins and condition on the
visible coordinates. The two resulting quantities compare
$\E_H\E_S[c(S)\prod_v G_v(S_v,L_v,u)]$ at $L_v$ and at $L_v\cup J_v$.
The only switch of rows was at the labels whose tags were reported.

Do the same for any proper subproduct, using a side report at an
omitted site and marginalizing further if necessary. These comparisons
hold at each $u$ separately. Dropping $C$ and keeping a single site
gives equality of its two $\bar G_v$'s, since another site can be
omitted. Consequently replacing every $G_v$ by $G_v-\bar G_v$ in the
main product leaves its difference unchanged. This applies to the
goal as well, because it uses just the side comparisons. If
$\pi_v=p(S_v=+1)$ then
\[
            G_v-\bar G_v=(\ind_{\{S_v=+1\}}-\pi_v)F_v .
\]
The difference of the main quantities is the difference of the two
sides of \eqref{eq:comparison} multiplied by the constant
\[
                      \E_S\left[c(S)
                         \prod_v(\ind_{\{S_v=+1\}}-\pi_v)\right].
\]
At the goal the original difference is the chosen cell difference,
so the constant is nonzero. This proves extraction.

For the converse take the given coordinate law and give all the new
root signs fair laws. A sign variable with conditional mean $\mu$ has
conditional probability $(1+a\mu)/2$ at $a$. Use the following means
in model $b$.
\begin{align*}
 \mu_C&=\lambda\prod_v S_v,&
 \mu_{D_{v\omega}}&=\lambda B_{v\omega b},\\
 \mu_{A_v}&=\lambda S_v\sum_{L\subseteq\Omega}
       F_v(L,u)\prod_{\omega\in\Omega} B_{v\omega,\ind_{\{\omega\in L\}}}.
\end{align*}
A sufficiently small positive rational $\lambda$ makes every row
strictly positive. Both models have the same calibration. In a side
report omitting $w$, averaging $S_w$ removes the interaction term of
$C$. The remaining $S_v$ remove the corresponding terms of $A_v$, and
each reported tag uses an unreported fair coin.

In a main report, expand the product of the factors $1+a\mu$.
Averaging the $S_v$ leaves the constant term and the term using $C$
and every $A_v$. In the latter term each masked label must use the
nonconstant part of its tag and the coin selected by that tag.
Otherwise an unreported fair coin appears to the first power.
Thus the unmasked choices are exactly the $L_v$ of
\eqref{eq:comparison} in model zero, and the choices in model one
are $L_v\cup J_v$, with the same observed factors. The comparison
gives equality in every main cell. For the $d=1+m+m|\Omega|$ signs
in the goal, putting $\chi(o)=\prod_{j=1}^d o_j$, $E_0=\varnothing$
and $E_1=\Omega$, the calculation gives
\begin{equation}\label{eq:goal}
 \Pr_b(O=o)=2^{-d}\left(1+\lambda^d\chi(o)
                              \E\prod_v F_v(E_b,u)\right).
\end{equation}
The goal laws differ. Both arguments use only field operations.
The assertion about unrestricted coordinate laws follows by factoring
a positive joint distribution into conditional rows in the given order.
\end{proof}

\subsection{Addressing the factors}\label{sec:address}
Each site will have a fixed list $K$ of entries, called slots, padded
by zeros if necessary. Give $K$ a disjoint copy $K'$ and let
$\Omega=K\sqcup K'\sqcup\{\alpha,\beta\}$. For each slot $p$, use
two addresses
\[
       \lo(p)=\{\alpha\}\cup(K\setminus\{p\}),\qquad
       \hi(p)=\{\alpha\}\cup K\cup\{p'\}.
\]
A pattern $P$ chooses a slot $P_v$ at every site. Write
$W_P(u)=\prod_v F_v(\lo(P_v),u)$. To require
$\E_H W_P=\E_H W_Q$, include the comparison with masks
$\{P_v,Q'_v\}$ and a comparison with masks $\{Q_v,Q'_v\}$ hiding
nothing. Starting at $\lo(P_v)$ the first mask leads to $\hi(Q_v)$.
The second comparison at $\lo(Q_v)$ identifies that high product
pointwise with the low product for $Q$. This reasoning never divides
by a possibly vanishing entry. These masks also impose conditions at
other starting addresses. We verify all of them in
Section~\ref{sec:realize}.

\section{A conservation law for integer multiplication}\label{sec:arithmetic}

Suppose $r$ is a nonzero real number with $|r|\ne1$. Consider
weighted arrows on pairs of real numbers. Along an ordinary step the
two coordinates are multiplied by $(r,t_j)$. A reset goes from
$(t_i,t_\ell)$ to $(1,1)$. If the net signed mass at every point is
zero and the total reset mass is nonzero, the reset endpoints must
belong to the same orbit under the steps, provided $t_j\ne0$. Indeed
steps never cross from one orbit to another. Hence
$t_i=r^{n_i}$ and $t_\ell=t_j^{n_i}$. Once $t_j=r^{n_j}$ this tests
$n_\ell=n_i n_j$.

The work is to enforce such a description using only
\eqref{eq:comparison}. We must obtain a usable $r$, exclude accidental
zero denominators, and infer the conservation law. A signed flow will
also allow negative exponents. No probability in a model will be
negative.

\subsection{The finite system of comparisons}

The input to this step consists of integer unknowns $n_i$, including
$n_0=1$, multiplication gates $g=(i,j,\ell)$ for $n_i n_j=n_\ell$,
and linear relations $U\sim V$ with
$\sum_{i\in U} n_i=\sum_{i\in V} n_i$. Here $U,V$ are sets. Repeated
terms can be supplied by distinct copies equated by singleton relations.
Include $g_*=(0,0,0)$ and a gate $(i,0,i)$ for each index. Add three
distinct copies $1,2,3$ of the unit and the relations
\begin{equation}\label{eq:copies}
 \begin{split}
   \{k\}&\sim\{0\} \quad(k=1,2,3),\\
   \{0,1,2\}&\sim\{1,2,3\},\qquad
   \{0,1,2\}\sim\{0,2,3\},\qquad
   \{0,1,2\}\sim\{0,1,3\}.
 \end{split}
\end{equation}
These redundant relations will justify divisions. The gates must
include all indices as first factors, including any copies just added.

The coordinates are independent roots $X,Y,Z$ and two mode bits. Only
$X,Y$ have unspecified size. Every site reads the mode bits. Each has
one reference slot, denoted by $-$, and the following additional slots.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Site & Further inputs & Further slots\\
\midrule
$T_i$ for each integer & none & on\\
$A$, $B$ & $X$, $Y$ respectively & two counters per gate at each site\\
$Z_*$ & $Z$ & step $\src$, reset $\rst$\\
$F$ & $X,Y,Z$ & arc $\arc_g$ and return $\ret_g$ for each gate\\
\bottomrule
\end{tabular}
\end{center}
Thus only the sink at $F$ has both $X$ and $Y$ as parents. In bracket
notation the first two entries select slots of $Z_*$ and $F$. Subsequent
entries specify nonreference choices at other sites, with $T_i$ denoting
the on slot. The bracket denotes the entire product $W_P$. Write
$[z,f\,|\,\cdots]$ and omit the bar if there are no other choices.

For each $g=(i,j,\ell)$ let its two counters $c$ have associated pairs
$(a,b)=(0,i)$ and $(j,\ell)$. For each such counter require pointwise
\begin{align}
 [\src,\arc_g\mid B_c]&=[\src,\arc_g\mid A_c,T_a],\label{eq:step}\\
 [\rst,\arc_g\mid B_c]&=[\rst,\arc_g],\qquad
 [\rst,\arc_g\mid A_c]=[\rst,\arc_g\mid T_b],\label{eq:reset}\\
 [-,\ret_g\mid A_c]&=[-,\ret_g\mid B_c].\label{eq:return}
\end{align}
Here $A_c,B_c$ denote the respective counter slots. Impose the following
equations after the indicated averages, always retaining the mode bits.
\begin{align}
 [-,\arc_g]&=[-,\ret_g]
       &&\text{average out $(Y,Z)$, and separately $(X,Z)$},\label{eq:marg}\\
 [\rst,\arc_g]&=[\rst,\arc_{g_*}]
       &&\text{average out $(X,Y,Z)$}.\label{eq:mass}
\end{align}
Let $P_U=[\rst,\arc_{g_*}\mid T_i\ (i\in U)]$, identifying a pattern
with its product when convenient. Require further
\begin{align}
 [\src,\arc_{g_*}]&=P_\varnothing
   &&\text{average out $(X,Y,Z)$},\label{eq:unit}\\
 P_\varnothing&=[-,-] &&\text{pointwise},\label{eq:ref}\\
 P_U&=P_V &&\text{average out $(X,Y,Z)$ for each $U\sim V$}.\label{eq:add}
\end{align}
All equations \eqref{eq:step}--\eqref{eq:add} stand for the masks
of Section~\ref{sec:address}, including the pointwise self comparisons
of their right sides.

Two more comparisons average out \emph{every} coordinate. Write
$P^1=P_{\{0\}}$ and $P^3=P_{\{0,1,2\}}$. Use masks $\hi(P^1_v)$
in the first and $\overline{\lo(P^3_v)}$ in the second, where a bar
denotes complement in $\Omega$. Include pointwise self comparisons
for $P^1,P^3$. Starting the first comparison at the empty sets
and the second at the low addresses shows that the two sides of the
goal are $\E W_{P^1}$ and $\E W_{P^3}$.

\subsection{What any disagreement implies}

\begin{lemma}[Extraction]\label{lem:extract}
If all required comparisons hold and the goal fails, there is an
integer solution with $|n_i|\le k_X$ for each $i$.
\end{lemma}
\begin{proof}
Fix a mode at which the two averages of $P^1,P^3$ differ. From now on
all averages in this proof are at that mode. Let the on and reference
entries at $T_i$ be $s_i,h_i$. Every $P_U$ average is a common scalar
times
\[
                   \prod_{i\in U}s_i\prod_{i\notin U}h_i .
\]
The scalar is nonzero. If $P^1$ has nonzero average then $s_0$ and
all $h_i$ except possibly $h_0$ are nonzero. The comparison with
$\{3\}$ in \eqref{eq:copies} also forces $h_0\ne0$.
If $P^3$ has nonzero average, the three triple comparisons force
$h_0,h_1,h_2$ to be nonzero and all other $h_i$ already occur there.
At least one case holds.

Thus $t_i=s_i/h_i$ is defined for every $i$, the average of
$P_\varnothing$ is nonzero, and \eqref{eq:add} gives
$\prod_{i\in U}t_i=\prod_{i\in V}t_i$. In particular
$t_0=t_1=t_2=t_3=r$. The discrepancy implies $r\ne r^3$.

\paragraph{The two values of $Z$.}
By \eqref{eq:unit} the step and reset products for $g_*$ both have
nonzero averages. Pick $z_0$ with a nonzero step product somewhere.
If the reset slot at $z_0$ were nonzero, the same arc would satisfy
both step and reset equations with nonzero references at $A,B$.
The unit counter would have initial ratio $r$, final ratio $1$
and step multiplier $r$, giving $r^2=1$. Hence the reset slot is zero
at $z_0$. It is nonzero at the other value $z_1$. By \eqref{eq:ref}
a nonzero reset product there also forces the reference slot at $Z_*$
to be nonzero at $z_1$.

\paragraph{Balance.}
Fix $g=(i,j,\ell)$. Give $(x,y,z)$ the signed weight
\[
          w(x,y,z)=\Pr(X=x,Y=y,Z=z)\,[-,\arc_g](x,y,z).
\]
Use the analogous weight $\widetilde w$ with $\ret_g$. At each $x$
divide the two entries of $A$ for $g$ by that site's reference,
obtaining a pair $a(x)$. Define $b(y)$ at $B$ the same way. A zero
reference permits any choice of pair, since both weights then vanish.
By \eqref{eq:marg}, $w$ and $\widetilde w$ have the same $x$- and
$y$-marginals, obtained by multiplying each conditional equality by
the mass of the retained coordinate. By \eqref{eq:return},
$\widetilde w$ is supported on $a(x)=b(y)$. Thus for every real
function $\phi$ on pairs,
\begin{equation}\label{eq:balance}
            \sum_{x,y,z}w(x,y,z)
                   \big(\phi(b(y))-\phi(a(x))\big)=0.
\end{equation}

For nonzero $w$ at $z_0$, the step slot is nonzero there, so
\eqref{eq:step} gives $b(y)=(r a_1(x),t_j a_2(x))$. At $z_1$,
\eqref{eq:reset} gives $a(x)=(t_i,t_\ell)$ and $b(y)=(1,1)$.
Moreover the sum of $w$ over $z=z_1$ is nonzero. Indeed
\eqref{eq:mass} gives the common nonzero average of $P_\varnothing$
using the reset slot, and changing that slot to its reference
multiplies the mass at $z_1$ by one fixed nonzero ratio.

\paragraph{Recovering the exponents.}
Test \eqref{eq:balance} with the indicator that the first coordinate
belongs to $r^\Z$. A step has identical endpoint indicators. The reset
contribution therefore forces $t_i\in r^\Z$. Every index occurs as
a first factor. Consequently all $t_i$ are nonzero and can be written
uniquely as $r^{n_i}$ with $n_i\in\Z$. Now test membership in
$\{(r^k,t_j^k):k\in\Z\}$. Steps preserve this test in both directions.
The reset forces $t_\ell=t_j^{n_i}$ and hence $n_\ell=n_i n_j$.
The product relations give the linear equations and $n_0=1$.

Finally test whether the first coordinate belongs to
$\{r^h:h\in\Z,\ h\le k\}$. For each $0\le k<n_i$ or $n_i\le k<0$
the resets contribute nonzero total signed mass. Some step must
cross this cut, and it can start only at first coordinate $r^k$.
Distinct $k$ require distinct values of $X$. This proves the size
bound, including for a negative base.
\end{proof}

\subsection{Realizing the integers}\label{sec:realize}

\begin{lemma}[Realization]\label{lem:realize}
An integer solution with $|n_i|\le N$ gives two rational models
agreeing on the studies and differing on the goal. We can take
$k_X=k_Y=2N+1$ and all binary row probabilities arbitrarily close
to $1/2$.
\end{lemma}

\begin{proof}
Here $N\ge1$. Take $X,Y$ independent uniform on $[-N,N]\cap\Z$,
and all binary coordinates fair and independent. For the moment
use a positive rational base $\rho$. At $T_i$ put $t_i=\rho^{n_i}$
in the on slot. At $A$ and $B$ the counters indexed by $(a,b)$
are $t_a^x,t_a^y$. Use the indicators of $z=0$ and $z=1$ in the
step and reset slots. All references other than the one at $F$
equal one.

For $g=(i,j,\ell)$ put
\[
     s_g(x)=\ind_{\{0\le x<n_i\}}-\ind_{\{n_i\le x<0\}}.
\]
Use the following slots at $F$, with $\refslot$ the reference.
\begin{align*}
 \arc_g(x,y,0)&=s_g(x)\ind_{\{y=x+1\}},&
 \arc_g(x,y,1)&=\ind_{\{x=n_i,\ y=0\}},\\
 \ret_g(x,y,0)&=\big(s_g(x)+\ind_{\{x=n_i\}}\big)\ind_{\{y=x\}},&
 \ret_g(x,y,1)&=0,\\
 \refslot(x,y,z)&=\ind_{\{x=1,\ y=0,\ z=1\}}.
\end{align*}
Thus for $n_i=-2,\ n_j=3$ the steps from $-2$ to $-1$ and from
$-1$ to $0$ each have coefficient $-1$. A reset of coefficient $+1$
goes from $-2$ to $0$. The second counter starts that reset at
$\rho^{-6}$ and ends it at $1$. This realizes multiplication by a
negative integer without introducing a second step direction.

In general $t_a^{n_i}=t_b$ for both counters. This verifies the
step, reset and return identities. The $x$-marginals in
\eqref{eq:marg} agree by the definition of the diagonal. The
$y$-marginals agree by
\[
       s_g(y-1)+\ind_{\{y=0\}}=s_g(y)+\ind_{\{y=n_i\}}.
\]
This includes $n_i=0$. Each reset has average
$w=1/(2(2N+1)^2)$, the unit has one step, and the unit reset
is the reference at $F$. The linear relations on exponents imply
\eqref{eq:add}. This gives \eqref{eq:step}--\eqref{eq:add} and the
averages $w\rho,w\rho^3$ at $P^1,P^3$.

\paragraph{Completing the entire arrays.}
We must still satisfy \eqref{eq:comparison} at \emph{every} permitted
tuple of starting addresses. Define $U_v^\rho(L)$ by the indicated
slot value at either address of that slot and zero elsewhere.
Let $D(L)=1$ if $L$ contains neither $\alpha$ nor $\beta$ and
contains equally many labels from $K$ and $K'$, and zero otherwise.
Take $\rho=2$. In each of the four equiprobable modes use the following
entries, applying the last column as a multiplier at $Z_*$ alone.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Mode & Entry at site $v$ & Multiplier\\
\midrule
1 & $U_v^\rho(L)$ & $1$\\
2 & $U_v^{1/\rho}(\overline L)$ & $\rho^4$\\
3 & $D(L)$ & $w\rho$\\
4 & $D(\overline L)$ & $w\rho^3$\\
\bottomrule
\end{tabular}
\end{center}
Under a pattern mask $\{p,q'\}$ the only slot address disjoint
from the mask is $\lo(p)$, and the only slot address containing
the mask is $\hi(q)$. Thus the only comparisons that can be
nonzero in mode 1 are exactly the ones verified above, including
the self comparisons. Complementation reverses these in mode 2.
Adding one primed and one unprimed label preserves the balance
test in both remaining modes.

For a mask $\hi(p)$ the available outside labels are $\beta$ and
the other primed labels. Mode 1 can contribute only after adding
the mask and only from the empty start. Mode 2 can contribute only
before adding it, from the full outside set. Modes 3 and 4 contribute
only before and after respectively, with empty and full outside starts
respectively. For the mask $\overline{\lo(p)}$ the outside labels are
$\alpha$ and the other unprimed labels. Mode 1 can now contribute
only before, from the full outside set, and mode 2 only after,
from the empty set. Modes 3 and 4 again require the empty and
full outside starts respectively. All sites use the same mode, so
mixed choices of starts give zero on both sides. In the two remaining
cases the averages, multiplied by four, are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Mask & All starts empty & All starts full outside\\
\midrule
$\hi(P^1_v)$ & $w\rho=w\rho$ & $\rho^4w/\rho=w\rho^3$\\
$\overline{\lo(P^3_v)}$ & $w\rho=\rho^4w/\rho^3$ & $w\rho^3=w\rho^3$\\
\bottomrule
\end{tabular}
\end{center}
At the goal only modes 3 and 4 survive, on opposite sides.
Their averages $w\rho/4,w\rho^3/4$ differ. Apply
Lemma~\ref{lem:comparison} with a sufficiently small rational
$\lambda$. All new root bits are fair and the remaining binary
means tend to zero with $\lambda$.
\end{proof}

\subsection{From a program to a measurement design}\label{sec:program}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite{dpr,matiyasevich} the halting set for programs run on input
zero has a Diophantine representation over the naturals. Replace
each natural witness by a sum of four integer squares using
Lagrange's theorem \cite{lagrange}. The resulting polynomial
equation with program number $e$ as parameter is equivalent to
a finite system of the form used in Section~\ref{sec:arithmetic}.
Use the unit to build constants, evaluate by additions and
multiplications, and use an empty sum for zero. A negative is given
by a sum equalling zero. Copies remove repeated summands. Add the
unit relations and redundant gates of that section.

All these operations and the production of the graph and reports are
computable before any solution is known. By
Lemmas~\ref{lem:comparison}--\ref{lem:realize} the target is determined
exactly when the program fails to halt. All failures in this construction
have rational witnesses. In particular, the same construction also proves
hardness for real models. Any set with computably enumerable complement
reduces to nonhalting by running its complement search on the given
input. Conversely we can enumerate all sizes and all rational model
pairs and check their reports. This proves completeness.

A computable bound on $k_X$ for a failure would bound all integer unknowns
by Lemma~\ref{lem:extract}. Checking a finite integer box would then
decide halting. This argument requires no decision procedure for rational
polynomial feasibility. Finally a sound and complete computable proof
checker would recognize nonhalting by searching through finite proof
strings, also impossible.
\end{proof}

For real models we can enumerate failures by running real quantifier
elimination at each size vector. This argument also works for the full
language of named or all-level interventions and for the value or sign
of a root effect. In particular determination for intervention reports with unrestricted
alphabet sizes is \coRE-complete, since the passive cases are included. To prove Theorem~\ref{thm:two} we next
restrict the graph and the target simultaneously.

\section{Two parents and one response}\label{sec:relay}

In the construction of Section~\ref{sec:arithmetic}, some binary
variables have many parents.
At the site $F$ a single row also depends on two unbounded indices.
A binary intermediate variable need not be able to transmit an
arbitrary function of those indices. We first show that one bit can
carry precisely the information about them needed by the witnesses.

\begin{proof}[Proof of Theorem~\ref{thm:two}]
\textit{Type guesses.}
Add two strings $L,R$ of independent root bits and two new sites
with only a reference slot. Besides the mode, they respectively read
$(X,L)$ and $(Y,R)$. Give the site $F$ the strings as additional
inputs. In main reports for pointwise comparisons, including self
comparisons, display both strings. In each main report averaging
out any coordinate hide both strings. The side reports still display
all coordinates. The number of bits will be fixed from the arithmetic
system alone.

Lemma~\ref{lem:extract} still applies. Indeed, include $L,R$ in
each sum defining a marginal weight. The new references multiply
all products. A zero at either reference makes the corresponding
weight vanish and creates no division problem. Where the weight
is nonzero the two counter ratios still depend solely on $x$ or $y$,
for fixed mode. In particular the two type guesses need obey no
conditions in an arbitrary model. Also, only positivity of the
joint law of $X,Y$ and independence of the other root bits from
this pair were used. For \eqref{eq:marg} we multiply a conditional
equality by the probability of the visible coordinate, valid for
any such joint law. This observation will allow the second graph
in the theorem.

\paragraph{A single relation.}
In the witness take each large alphabet to be the disjoint union
\[
 I=\coprod_{g=(i,j,\ell)}
    \{(g,k):\min(0,n_i)\le k\le\max(0,n_i)\}.
\]
Give $X,Y$ independent uniform laws on $I$. The unit gate ensures
$|I|\ge2$. In modes 1 and 2 use the construction of
Lemma~\ref{lem:realize} on each gate's own block and set its arc
and return entries to zero elsewhere. Use the unit reset as the
reference at $F$. The counters for a gate at elements of other
blocks may be arbitrary, since there the gate has zero weight.

For $x=(g,k),\,y=(g,h)$ in the same block, let $M(x,y)$ be one
when at least one of the following holds, and zero otherwise.
\[
                 h=k,\qquad h=k+1,\qquad (k,h)=(n_i,0).
\]
Put $M=0$ across blocks. The type of an element $(g,k)$ records
$g$, the sign of $n_i$, the parity of $k$, and four more bits
\[
       k=0,\qquad k=-1,\qquad k=n_i,\qquad k<\max(0,n_i).
\]
These types have a fixed finite code space determined by the number
of gates. Let $L,R$ be independent uniform guesses of the codes.
Use the indicators of correct guesses for the new reference slots
in modes 1 and 2.

When $M=1$ the types determine all arc and return coefficients.
A reset has $k=n_i$ and $h=0$. A step requires distinct parities,
$k<\max(0,n_i)$ and either $h\ne0$ or $k=-1$. A diagonal requires
equal parities and excludes resets with $n_i\ne0$. Thus when
$n_i=-1$ the same pair can be both a step and a reset. When $n_i=0$
it can be both a diagonal and a reset. The step coefficient is
the sign of $n_i$ on the step range. On the diagonal,
$s_g(k)$ is that sign times the last type bit. These rules also
recover the unit reset. We may therefore take every entry at $F$
to have the form
\begin{equation}\label{eq:relation}
              M(x,y)H(L,R,z,\text{mode},\text{address}).
\end{equation}
For incorrect guesses the two extra sites make both products zero.
In each averaged balance the probability of correct guesses is
constant. The common reset mass is now
$w=1/(2|I|^2|\Lef|\,|\Rig|)$ where $\Lef,\Rig$ are the two string
spaces.

In modes 3 and 4 take the balance tests of
Lemma~\ref{lem:realize} at all sites, including the two new ones.
Multiply the entry at $F$ by $M/\E M$, permissible because all
diagonal pairs belong to the relation. This multiplies both sides of
a pattern comparison by the same factor at fixed coordinates,
and its average is one in each special comparison and the goal.
Using the new $w$ throughout gives exactly the previous verification.
In particular \eqref{eq:relation} holds in every mode.

\paragraph{The two graphs.}
Add a binary sign $J$ with parents $X,Y$. At the sink for $F$ remove
both large inputs and use $J$ instead. Report $J$ in calibration alone.
In a witness take $\E[J\mid X,Y]=\tau M(X,Y)$ with $0<\tau<1$.
Replace $MH$ by $JH$ in the mean at that sink. First tabulate $H$
for every guess, setting unused codes to zero in modes 1 and 2.
Choose a rational $\lambda>0$ satisfying the earlier bounds and
$\lambda\,2^{|\Omega|}\max |H|<1$.
This controls the sum over addresses for either sign of $J$,
even on incorrect guesses. Averaging over $J$ multiplies the intended
mean by $\tau$ in both models. Every product in~\eqref{eq:comparison}
uses this site once, so the equalities and the goal discrepancy persist.
Conversely, in any pair of agreeing models, calibration
fixes the common row of $J$ and the conditional row at the sink.
Summing out $J$ conditionally on $X,Y$ gives exactly an allowed
common row in the preceding design. This proves the reduction when
the two large variables are roots.

For the adjacent case in Figure~\ref{fig:graphs} use the arrows $X\to J$, $X\to Y$ and $J\to Y$
in place of the two arrows into $J$. Every witness just given
transfers by factoring its positive joint law of $(X,J,Y)$ in that
order. For extraction, summing out $J$ given $X,Y$ again gives an
allowed row. The resulting law of $X,Y$ has full support and can
be dependent, which was allowed above. Now $X,Y$ have no common
child.

\paragraph{Reducing indegree.}
A sink with too many parents now reads at most one large input $t$.
The following construction uses a separate tree at each such sink,
reporting internal nodes only in calibration. This use of binary trees
for products is related to Blaschke's degree reduction
\cite[\S3]{blaschke}. We need to keep a possible large input at just
the leaves. For $k$ binary sign inputs $b$ and any desired function
$f(t,b)$ expand
\[
 f(t,b)=\sum_{D\subseteq[k]}c_D(t)\prod_{j\in D} b_j,
 \qquad
 c_D(t)=2^{-k}\sum_{b'}f(t,b')\prod_{j\in D}b'_j .
\]
This is the usual Fourier expansion on the cube \cite{odonnell},
immediate from $\prod_j(1+b_j b'_j)=2^k\ind_{\{b=b'\}}$. Omit $t$
if absent. Start branch $D$ with a fresh sign of mean $a_D(t)$.
Multiply by each indicated binary input with a gate of conditional
mean $\eta xy$ on inputs $x,y$, where $0<\eta<1$. Combine all
branches by a balanced binary tree with gate means $\eta(x+y)/2$.
Taking
\[
                       a_D(t)=2^k\lambda c_D(t)\eta^{-k-|D|}
\]
gives output mean $\lambda f(t,b)$, with all rows positive for
small enough $\lambda>0$. The topology uses all subsets and is
independent of the entries and of the size of $t$. For the product
at $C$ use just a multiplication tree so that each input occurs
once. Keep the tags unchanged. All scales can change by common
positive factors without affecting the preceding comparisons,
as seen by expanding the terms in \eqref{eq:goal}.

In arbitrary models the different trees are independent given their
inputs, with the conditional rows common to the two models by
calibration. Summing out their internal nodes first recovers admissible
sink rows. This proves the assertion for marginal targets in both
graph classes.

\paragraph{One treatment.}
For the effect we adapt the arm-reversal, product, and pooling
construction of Blaschke~\cite[\S3, pp.~4--5]{blaschke} so that both
arms are implemented inside the same two-index system. To center the
discrepancy, add one fair coordinate bit in the witness, reported
where the mode is reported. On its first value keep the earlier
construction. On its second value complement all addresses and negate
one site's entries. An equation at $L_v$ with mask $J_v$ is then
the old equation in reverse starting at $\overline{L_v\cup J_v}$,
with both sides negated. The averages at the two goal endpoints
are now $\pm w(\rho-\rho^3)/8$. The representation
\eqref{eq:relation} persists. For extraction the extra bit merely
enlarges the mode.

Add a binary root treatment $T$ as one additional input to the product
at $C$, before making the tree. Report it in every existing study.
Add a response $Y_0$ with inputs $O$ and one study of $(O,Y_0)$
pooling both arms. If necessary implement the response with another
private product tree, including all its internal nodes only in the
pooled study. The treatment has exactly one child. The response and
treatment never occur in the same report.

If there is no integer solution, condition the old reports on either
arm. The conditional models agree there, so the preceding argument
fixes the law of $O$ in each arm. The pooled report fixes the
conditional response law given $O$ by positivity. This law also applies
within each arm since all treatment paths to the response pass
through $O$ and the response tree reads only $O$. Consequently the
risks in both arms agree, even for a possibly unfair root.

Given an integer solution choose a fair root and multiply the product
at $C$ by $T$. The calculation of \eqref{eq:goal}, with the new
scales absorbed into $g>0$, gives up to exchanging the models
\[
    \Pr_b(O=o\mid T=t)
         =2^{-d}\bigl(1+(-1)^b t\,g\,\chi(o)\bigr).
\]
The pooled law is uniform. Use the same response tree in both models
with conditional mean $\eta'\chi(O)$ for some $\eta'>0$. Thus the
new study agrees even on the internal nodes, and the two effects on
the probability of response $+1$ are $\pm\eta'g$.

The designs are computable and all variables occur in the studies.
A disagreement on an effect or its sign implies a disagreement on
$O$ in some arm and hence an integer solution. The same reductions
and enumerations as in Section~\ref{sec:program} therefore give all
the stated conclusions.
\end{proof}

\section{Hidden causes in the finite test}\label{sec:hidden}

We return to exact determination. A hidden variable here is never
measured or set, and its size is always unspecified. Write $V$ for
the remaining vertices. In this section specified sizes may be any
integers at least two, and each study and the target supply
\emph{all} assignments to their respective intervention sets.

We use the graph operation of Evans \cite[preprint, Lemma~3.7]{evans}.
For a hidden vertex $U$ with parents $P$, delete all incoming arrows
and make every member of $P$ a parent of every child of $U$. Keep
$U$ as an independent root. Apply the operation to every hidden
vertex. The resulting parents of an observed vertex are precisely the
starts of paths to it with only hidden internal vertices. Indeed each
added arrow contracts such a path, and any such path is shortened
whenever one of its internal vertices is processed. No cycle is created.

\begin{lemma}[Positive replacement]\label{lem:hidden}
This replacement preserves determination over all finite sizes under
strict positivity of every local row.
\end{lemma}
\begin{proof}
For one step let the new root $N$ store one independent draw from
the original row of $U$ for each possible $p$ on $P$. Each child
reads the entry at the actual $p$. All list probabilities and child
rows are positive and the joint law off $U$ is unchanged under each
allowed intervention.

The reverse step cannot simply copy a deterministic proposal into
the child's output, since that would violate positivity. For each
child $c$ let $q$ range over all settings of its original parents
other than $U$. For each $p,n$ let $b_{c,q}$ be the row of this
child in the new graph at these inputs. Use any positive row for
inconsistent settings of shared parents. Since the tables are finite
and positive, choose $\xi\in(0,1)$ so small that every vector
\[
          b'_{c,q}=\frac{b_{c,q}-\xi\,\mathrm{Unif}_c}{1-\xi}
\]
is positive, where $\mathrm{Unif}_c$ is uniform on the alphabet of $c$.
A level of $U$ is now a list of proposals, one output for each
$(c,q)$. Given $p$, mix over $n$ with the root probabilities of $N$.
Conditional on $p,n$ fill the list independently with the respective
laws $b'_{c,q}$. Every list has positive conditional probability.

Each child chooses its indicated proposal with probability $1-\xi$
and draws uniformly otherwise. For any fixed joint cell the factors
of distinct children use distinct list entries. Integrating the list
given $p,n$ recovers the product of their rows $b_{c,q}$, including
when one child causes another. Any intervened children simply omit
their factors. Finally average over $n$. The construction works on
both models at common sizes since the list space depends only on the
alphabets. A hidden vertex without children can have any positive
law on two states. Repeating in reverse order proves the claim.
\end{proof}

The use of deterministic response lists and finite disturbances is
classical in this problem; see, for example,
Balke and Pearl~\cite{balke},
\cite[preprint, Proposition~1]{duarte}, \cite[Theorem~1]{zhang} and
\cite[\S2]{sachs}. The uniform part in the reverse step above ensures
positive conditional rows even at full configurations of the hidden
parents. Positivity of the observed joint alone would be weaker.

On the new graph join two observed vertices if they share a hidden
parent. The connected components using only these joins, with isolated
vertices included, are the \emph{districts}. Set $B$ equal to the
observed vertices of unspecified size having a child. For
$v\in V\setminus B$ keep the given size or use two if unspecified.
Let $D=\prod_{v\in V\setminus B} k_v$ at these sizes and let $s$
count the distinct intervention sets including the empty set.

\begin{proposition}[One test with hidden parents]\label{prop:hidden}
Assume that no member of $B$ has a hidden parent, and that each
district together with its observed parents contains at most one
member of $B$. For $V\ne\varnothing$ use the following sizes in the
new graph. Give each $X\in B$ exactly $2sD$ levels and give each hidden
root exactly $s\prod_{v\in V}k_v$ levels, using the just specified
observed sizes in this product. Determination at these sizes is
equivalent to determination on the original graph at all sizes.
Hence the problem is decidable. With no observed vertices all reports
are trivial.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:hidden} we may work in the new graph. Use the
independent randomizations of the intervention sets and reduce
the unspecified observed sinks to two levels as in
Section~\ref{sec:finite}. Integrating out the hidden roots groups
the observed factors by district, as in the usual factorization
by common causes \cite[Lemma~2]{tianfactor}. Each hidden root with children
contributes to just one such term. That term reads only the district
and its observed parents.

Each $X\in B$ has a singleton district, contributing its own row.
Group this with all district terms having $X$ as parent. The groups
are disjoint by hypothesis. At each $X$ apply Lemma~\ref{lem:cone}
to the vectors of grouped products over the two models, $s$
randomizations and $D$ assignments, preserving the level of the
chosen target cell if needed.

To check normalization, a district containing a child of $X$ may
also contain a parent of $X$. Keep all nondescendants fixed. In
the preserved sum identity for this group, sum over just the
descendants of $X$ in the grouped districts, in reverse topological
order. Expand the hidden-root averages first. Each descendant row
sums to one when reached. All factors left other than the row at
$X$ are independent of its level. Averaging them over the hidden
roots gives a common strictly positive factor, which cancels.
This proves normalization at every parent setting. The argument of
Section~\ref{sec:finite} now preserves agreement and the discrepancy.
Split levels as needed to reach the prescribed sizes.

It remains to bound the hidden roots. This is the familiar
Carath\'eodory reduction of source alphabets in causal and correlation
networks~\cite{fritz,wolfe}, used for example in
\cite[Proposition~2]{rosset}, \cite[preprint, Appendix~B]{fraser},
\cite[preprint, Proposition~1]{duarte} and \cite[Theorem~4.5]{toy1}.
In each model separately, vary just one root distribution. Stack the
joint cells on $V$ for all $s$ randomized regimes into a vector of
length $d=s\prod_{v\in V}k_v$. It is a mixture of the conditional
vectors given the root level. They lie in a common affine space of
dimension at most $d-1$, since the cells of the passive law sum
to one. Retain at most $d$ positive weights, splitting to exactly $d$
and copying the child rows. Repeat for each root. All interventions
are recovered by conditioning on the randomized assignments.
This proves the one-test equivalence. Real quantifier elimination
finishes the decision procedure.
\end{proof}

\section{A gap in the study tolerances}\label{sec:promise}

We now ask what can be decided if the studies are allowed to disagree.
Unlike exact determination, the question admits a finite search on
\emph{every} graph with two unspecified sizes, provided the search
may use a slightly larger tolerance at the studies.

Let $U$ be the set of all vertices of unspecified size. Reported and
unreported vertices are both allowed. The remaining sizes can be
any given integers at least two. Each of $M=m+1$ reports specifies
a single intervention on vertices outside $U$, possibly empty,
and a marginal to be measured. The first $m$ are studies and the
last is the target. For two models at common sizes write
\[
 d_j=\TV(p_j,q_j)=\tfrac12\sum_a |p_j(a)-q_j(a)|
                  =\max_E\{p_j(E)-q_j(E)\}.
\]
The maximum is attained by the cells where $p_j\ge q_j$.
We approximate this \emph{vector of distances}, whose length stays
fixed even as the numbers of measured outcomes grow.

\begin{theorem}[One-sided promise]\label{thm:promise}
Assume each vertex in $U$ having a parent in $U$ is joined by an
arrow, in either direction, to every other member of $U$. For rational
$\delta_j\ge0$, $\Delta\ge0$ and $\varepsilon>0$ one algorithm
distinguishes the following cases, both over positive real models
and over positive rational models.
\begin{enumerate}[label=(\alph*)]
\item Every pair with $d_j\le\delta_j+\varepsilon$ for $1\le j\le m$
has $d_M\le\Delta$.
\item Some pair with $d_j\le\delta_j$ for $1\le j\le m$
has $d_M>\Delta$.
\end{enumerate}
Either answer is allowed outside the two cases.
\end{theorem}

\begin{theorem}[Finite list of distances]\label{thm:net}
Under the same graph assumption, for any rational $\varepsilon>0$
one can compute a finite list of rational vectors, each realized
by two positive rational models. The distance vector of any two
positive real models is within $\varepsilon$ in every coordinate
of some vector on this list.
\end{theorem}

The assumption holds when $|U|\le2$, when there are no arrows within
$U$, or when any two vertices of $U$ are joined. The difference
between the conclusions matters. A list of approximations need not
tell us if a positive target distance is possible at all. In
Theorem~\ref{thm:promise} we can set $\Delta=0$. The construction
will preserve the difference on one event in the target, without
knowing a lower bound on the difference. By contrast, a known large
target discrepancy at \emph{exact} study agreement, as in Blaschke's
unrestricted construction \cite{blaschke}, places the gap on the other
side of the implication.

\subsection{No arrows among the unspecified vertices}\label{sec:noarrows}

Suppose first that there are no arrows within $U$. Put $r=|U|$,
let $D$ count assignments $z$ off $U$, and let $d_i^*$ count parent
settings at $i\in U$. Write $x$ for an assignment on $U$. For
$i\in U$ let $\mu_i$ be the equally weighted average of its rows in
the two models over all parent settings. In model $b\in\{p,q\}$
divide the row used at $z$ by $\mu_i$ entrywise to get a function
$a_i^b(x_i,z)$ bounded by $B_i=2d_i^*$. On any set $C\subseteq U$
of roots having the same law across the pair we may take
$a_i^b=B_i=1$. Put $A=\prod_{i\in U} B_i$.

In each regime $u$ the joint mass relative to the auxiliary product
measure $\mu=\prod_i\mu_i$ and counting measure on $z$ is
\begin{equation}\label{eq:ratio}
       g_b^u(x,z)=h_b^u(x,z)\prod_i a_i^b(x_i,z),\qquad
       \sum_z g_b^u(x,z)\le A .
\end{equation}
Here $h_b^u$ is the product of factors off $U$, including the
intervention indicators. For each fixed $x$ this product sums to
one over $z$ by the acyclic factorization with $U$ fixed. The measure
$\mu$ is only a reference. Members of $U$ may be statistically
dependent through the remaining vertices.

\begin{proposition}[Sampled alphabets]\label{prop:sample}
For each $N\ge2$ there is a pair with exactly $N$ levels at every
$i\in U$ such that
\begin{equation}\label{eq:sample}
 \max_j |d'_j-d_j|
 \le \frac{A}{\sqrt N}
     \left(\sqrt{r(D+1)}+\sqrt{2r\log M}+r-|C|\right).
\end{equation}
Rational input models permit rational replacements.
\end{proposition}

This use of independent lists is related to uniform source
approximations for latent causal models
\cite[preprint, Theorem~3]{fraser} and to product-form Monte Carlo estimators
\cite[Theorem~1 and Corollary~1]{kuntz}. Here a list index can itself
be reported. We must control distances both when averaging out the
index and when retaining it inside an absolute value.

\begin{proof}
At each $i$ sample a list of $N$ independent draws from $\mu_i$,
independently across vertices. Its positions form the new alphabet,
even if entries coincide. Each bounded row reads the former values
of its parents. At position $k$ of list $i$ use for now the
unnormalized mass $a_i^b(x_{ik},z)/N$.

Write $E_T$ for averaging with the original reference factors on
$T\subseteq U$ and $\widehat E_T$ for averaging with the lists.
For a vector function $f$ of those variables,
\begin{equation}\label{eq:variance}
 \E\|\widehat E_T f-E_T f\|_2^2
 \le \big(1-(1-1/N)^{|T|}\big)E_T\|f\|_2^2
 \le \frac{|T|}{N} E_T\|f\|_2^2 .
\end{equation}
Indeed expand the squared norm for centered $f$ using two independent
tuples of list positions. If they have no positions in common the
expected inner product is zero. Otherwise Cauchy--Schwarz bounds
it by the centered second moment. This elementary bound suffices
here. For sharper product-estimator variances see \cite{kuntz}.

For report $j$ showing $R\subseteq U$ in regime $u$, let $F(x)$
be the vector $(g_p^u-g_q^u)/2$ summed over the unreported bounded
variables. It has at most $D$ entries and $\|F(x)\|_1\le A$.
Before normalization the discrepancy and its original value are
\[
 \widetilde d_j=\widehat E_R\|\widehat E_{U\setminus R}F\|_1,\qquad
 d_j=E_R\|E_{U\setminus R}F\|_1 .
\]
By \eqref{eq:variance}, replacing the inner empirical average by
the true one costs at most $A\sqrt{D(r-|R|)/N}$ in expected absolute
error, using independence of the outer lists and
$\|w\|_1\le\sqrt D\|w\|_2$. For the outer average the scalar
integrand lies in $[0,A]$, giving error at most $A\sqrt{|R|/N}$.
The sum is at most $A\sqrt{r(D+1)/N}$ by Cauchy--Schwarz.

Changing one sampled position changes
$Z_j=|\widetilde d_j-d_j|$ by at most $2A/N$ since only a fraction
$1/N$ of the tuples change. The bounded differences argument
\cite{hoeffding,mcdiarmid} gives
\[
            \E \exp(t(Z_j-\E Z_j))
                        \le\exp(t^2r A^2/(2N)).
\]
Indeed the successive conditional expectation increments from revealing
the $rN$ positions have conditional mean zero and range length at most
$2A/N$. The second derivative of each conditional log moment generating
function is a tilted variance, at most a quarter of the squared range.
Integrate twice and condition successively. By bounding the exponential
of a maximum by a sum, the expected maximum exceeds the largest mean
by at most $\log(M)/t+trA^2/(2N)$ for any $t>0$. Taking the infimum
gives the second term of \eqref{eq:sample}.

Finally divide each sampled row by its sum
$H_i^b(z)=\widehat E_{\{i\}}a_i^b$. This sum is positive, has mean
one, and variance at most $(B_i-1)/N$ since $(a_i^b)^2\le B_i a_i^b$.
Thus
\[
      \E\max_z |H_i^b(z)-1|
        \le \sqrt{d_i^*(B_i-1)/N}\le B_i/\sqrt N ,
\]
with zero error on $C$. In each joint cell the unnormalized mass
is the normalized one times $\prod_i H_i^b(z)$. A telescoping product
bounds the total $\ell^1$ change in any regime by
$\sum_{i\notin C,\ i\in U}(A/B_i)\max_z |H_i^b(z)-1|$.
Projection to a marginal contracts this norm. Taking half the sum
over the two models adds at most $(r-|C|)A/\sqrt N$ in expectation
simultaneously over all reports. Some lists therefore achieve
\eqref{eq:sample}. All row operations preserve rationality.
\end{proof}

\subsection{Preserving the target difference}\label{sec:keep}

A different compression makes room for exact side conditions.
We use an elementary form of approximate Carath\'eodory, related
to Maurey's lemma \cite{pisier,combettes}. Preserving scalar moments
and including a further function in the reduction is also used in
positive quadrature \cite[\S2.1, Algorithm~1]{hayakawa}. No optimal
support size is intended here.

\begin{lemma}\label{lem:balance}
Let $\mu$ be a probability law on a finite set. Let $v$ be a vector
function with a weighted Euclidean norm, and let $h_1,\dots,h_l$ be
scalar functions. For each integer $t\ge1$ there is a probability
law $\nu$ on at most $(l+2)t$ points of the support of $\mu$ with
\[
       E_\nu h_j=E_\mu h_j,\qquad
       \|E_\nu v-E_\mu v\|^2\le t^{-1} E_\mu\|v\|^2 .
\]
For data and norm weights in any subfield of $\R$ the law may
be taken over the same field.
\end{lemma}
\begin{proof}
Write $m_0=E_\mu v$ and start at $r_0=0$. At step $a$ use
Carath\'eodory's theorem on the $l$ means and the single scalar
$\|r_{a-1}+v-m_0\|^2$ to find a law $b_a$ on at most $l+2$ old
points preserving these means under $\mu$. Put
$r_a=r_{a-1}+E_{b_a}v-m_0$. By Jensen's inequality
\[
 \|r_a\|^2\le E_\mu\|r_{a-1}+v-m_0\|^2
           =\|r_{a-1}\|^2+E_\mu\|v-m_0\|^2.
\]
For $\nu=t^{-1}\sum_{a=1}^t b_a$ the vector error is $r_t/t$.
All affine dependences in the support elimination can be found by
linear algebra over the given field.
\end{proof}

Let $J$ be the number of distinct regimes of the $m$ studies,
counting assignments as part of a regime. The target can have
a different regime. In the next proposition take $C=\varnothing$
in \eqref{eq:ratio}.

\begin{proposition}\label{prop:keep}
If there are no arrows within $U$, for any integer $t\ge1$ we can replace
a given pair by one with any prescribed sizes
$k'_i\ge(2d_i^*+m+3)t$ on $U$ such that
\begin{equation}\label{eq:keep}
     d'_M\ge d_M,\qquad
     d'_j\le d_j+r\sqrt{AJD/(2t)}\quad(1\le j\le m).
\end{equation}
Rational input pairs admit rational replacements.
\end{proposition}

\begin{proof}
Fix an event $E$ attaining the target distance. Write
$g^u=(g_p^u-g_q^u)/2$ before projection to the reported variables.
For every regime,
\[
    E_\mu\|g^u(x,\cdot)\|_2^2
       \le \tfrac A4 E_\mu\sum_z(g_p^u(x,z)+g_q^u(x,z))=A/2,
\]
by nonnegativity and the entry bound in \eqref{eq:ratio}. This
estimate persists as we change the reference laws one at a time,
because we will keep the ratios and preserve every row sum.

At $i$ apply Lemma~\ref{lem:balance} to $\mu_i$, taking as vector
function all entries of $g^u$ over the $J$ study regimes and the $D$
bounded assignments, as well as the other positions $x_{-i}$. Sum
squared norms over regimes and bounded assignments and average over
$x_{-i}$ with their current product weights. Use the following scalar
constraints.
\begin{enumerate}
\item Preserve the mean of $a_i^b$ for each model and each parent
setting at $i$. These $2d_i^*$ conditions make the rows
$\nu_i(x_i)a_i^b(x_i,z)$ stochastic.
\item Preserve the difference on $E$. With the remaining reference
factors fixed, it is the mean of one function of $x_i$.
\item For every study showing $i$, preserve its current distance.
The weight at its reported level $x_i$ factors out of the cell
difference and through the absolute value, so each such constraint
is a single mean.
\end{enumerate}
Restrict the rows at children to the retained parent settings. A study
hiding $i$ averages over this coordinate before projection. Its
distance changes by at most
\[
 E_{\mu_{-i}}\| (E_{\nu_i}-E_{\mu_i})g^u\|_1
                   \le \sqrt{AJD/(2t)}
\]
by the lemma and Cauchy--Schwarz. With no studies these estimates
are vacuous. Repeat at each $i$. The target event still realizes
the original difference, reading retained levels by their original
names. Split retained levels into copies with common proportions
in the two models and identical child rows to reach the prescribed
sizes. This preserves every distance. The scalar constraints,
including the absolute values, are rational for rational data.
\end{proof}

\begin{proposition}[Two measured roots]\label{prop:roots}
Suppose $U=\{X,Y\}$ consists of roots, each measured by at least one
study. For any pair agreeing exactly on the studies and any integer
$t\ge1$, prescribe any sizes $k'_X\ge3t$, $k'_Y\ge(J+3)t$.
There is a new pair at these sizes with at least the original target
distance and study distances bounded as follows.
\[
\begin{array}{c|ccc}
 \text{Roots shown by the study}&\text{both}&\text{one}&\text{neither}\\
 \hline
 \text{Bound}&0&\sqrt{JD/(2t)}&\sqrt{2JD/t}
\end{array}
\]
Rational pairs again allow rational replacements.
\end{proposition}

\begin{proof}
The root laws $\mu,\nu$ are common to the two models by agreement.
Write $g^u(x,y)$ for half the difference of conditional vectors
on the $D$ bounded assignments given $x,y$ in study regime $u$.
Then $\|g^u(x,y)\|_2^2\le1/2$. Let $w(x,y)$ be the conditional
difference on a maximizing event of the target, using its own regime.

Apply Lemma~\ref{lem:balance} to $\mu$ with the single scalar
$E_\nu w(x,Y)$ and the vector of all $g^u(x,\cdot)$, summing squared
norms over $u$ and averaging over $\nu$. This gives $\mu'$ on at most
$3t$ points. Put
\[
 A_u(y)=\|(E_{\mu'}-E_\mu)g^u(X,y)\|_1,\qquad
 E_\nu A_u\le\sqrt{JD/(2t)}.
\]
For the second step use the corresponding vector for $y$ with the
squared norm averaged over $\mu'$. Preserve $E_{\mu'}w(X,y)$
and all $A_u(y)$. This gives $\nu'$ on at most $(J+3)t$ points
with
\[
 E_{\nu'}A_u=E_\nu A_u,\qquad
 E_{\mu'}\|(E_{\nu'}-E_\nu)g^u(x,Y)\|_1\le\sqrt{JD/(2t)} .
\]
A study showing both roots has zero projected difference at every
retained pair since it did originally. Showing only $Y$ gives a
distance at most $E_{\nu'}A_u$, and showing only $X$ gives the other
bound. Showing neither costs at most their sum by the triangle
inequality, first changing $\mu$ under $\nu$ then $\nu$ under
$\mu'$. The target event and the final splitting of levels work
as in Proposition~\ref{prop:keep}.
\end{proof}

For passive studies with the remaining $n-2$ vertices binary, take
$4\lceil 2^{n-1}/\varepsilon^2\rceil$ levels at \emph{each} root.
Every exactly agreeing pair has a replacement with study errors at
most $\varepsilon$ and no loss in target distance. With one other
binary variable and $\varepsilon=1/10$, this gives $1600$ levels.
The number of studies does not enter this bound.

\subsection{Arrows between unspecified vertices}\label{sec:joining}

Assume the graph condition of Theorem~\ref{thm:promise}. Let
$S\subseteq U$ consist of the vertices having no parent in $U$.
There are no arrows within $S$. Every vertex in $S$ is a parent of
every vertex of $U\setminus S$, and vertices of $U\setminus S$ are
pairwise joined. Process the latter vertices one at a time, starting
with the last in a topological order. During this part of the
construction we permit zero probabilities in intermediate rows.

At a step let $Z$ be the last vertex still to process and let $W$
be the other vertices whose sizes are still unbounded, including
$S$. All of $W$ are parents of $Z$. Let $c\ge2$ bound the sizes
of the remaining vertices. In particular every child of $Z$ has
size at most $c$.

\begin{lemma}\label{lem:labels}
For any integer $h\ge1$ we may replace the pair so that the size
of $Z$ is at most $L^{2^n}$ where
\begin{equation}\label{eq:labels}
           L=1+(ch+1)^{2nc^{n+1}}\,2^{M c^n}.
\end{equation}
The sizes in $W$ may increase. All other sizes are unchanged. Each
distance changes by at most $2n/h$ and the target distance does
not decrease.
\end{lemma}

\begin{proof}
\textit{Round the child rows.}
Fix a maximizing event in the current target. Its probability difference
is affine in each individual row of each model with the others fixed.
At each child of $Z$ round each entry of its rows down to a multiple
of $1/(ch)$ and give the remaining mass to a value with the largest
coefficient in this affine function. Recompute the coefficients
after each row. The event difference never decreases. Each modified
row changes in $\ell^1$ by at most $2/h$. Coupling the old and new
variables in topological order until they first differ bounds total
variation in a regime by the sum of the largest row changes in total
variation at each vertex. Thus changing all child rows in both
models changes any distance by at most $2n/h$.

\paragraph{What to retain about $Z$.}
For each $T\subseteq W$ form a label $\ell_T(z,x_T)$ with two parts.
\begin{enumerate}
\item For each child of $Z$ whose parents in $W$ are exactly $T$,
store its rounded rows in both models, for every assignment of its
other parents outside $W\cup\{Z\}$.
\item For each report showing $Z$ and exactly the set $T$ from $W$,
and each assignment of its reported bounded variables, store one bit
indicating whether the first model assigns at least the mass of the
second to that cell.
\end{enumerate}
The rows need at most $2nc^{n+1}$ integers in $[0,ch]$ and the
comparisons need at most $M c^n$ bits. Encode these labels by residues
modulo $L$, with arbitrary default rows on unused codes.

\paragraph{Who can read each label?}
Giving all the labels to $Z$ directly can expose unreported information.
For instance, with $W=\{X\}$, give $X$ an extra uniform residue $r$,
and give $Z$ the pair $(\ell_\varnothing,\ell_{\{X\}}-r)$.
Only when $X$ is also shown can the second label be read.
This is additive sharing, using independent shares for separate sets
as in Ito, Saito and Nishizeki \cite{ito} and \cite[\S3.3]{beimel}. We apply it
simultaneously to the conditional rows and the signs of cell differences.

In general each $v\in W$ keeps its old value and draws fresh independent
uniform residues $r_v(T)$ for $T\subseteq W$ with $v\in T$. At $Z$
draw the old value internally by its original row and output only
\begin{equation}\label{eq:residues}
          \left(\ell_T(z,x_T)-\sum_{v\in T}r_v(T)
                     \ \bmod L\right)_{T\subseteq W}.
\end{equation}
This uses only parents of $Z$. A child with parents $T$ in $W$
recovers $\ell_T$ and uses the recorded row. All other vertices
ignore the extra residues. Thus one may generate the new joint law
by generating the rounded old law, drawing independent residues and
performing the prescribed replacements. This remains true under
each allowed intervention, since no vertex in $W\cup\{Z\}$ is set.

\paragraph{Distances after the replacement.}
A report showing $Z$ and exactly $T$ from $W$ recovers the bit
of its old cell. The event where this bit is one has the old
maximizing probability difference. On the other hand, the new report
can be simulated from the old one by a common stochastic map.
Generate the visible residues independently. For subsets of $T$
all entries in \eqref{eq:residues} can then be computed from the
old report. Every other entry has a fresh unreported uniform summand
used nowhere else in the report and is therefore independent uniform.
A report omitting $Z$ gains only fresh independent residues. Total
variation cannot increase under a common stochastic map. Hence all
distances after the rounding are kept exactly. The output alphabet
of $Z$ has size $L^{2^{|W|}}$, proving the bound.
\end{proof}

\subsection{The algorithms}

If $n=0$, every report is a point mass. The distance list consists
of the zero vector alone and the promise test returns (a). Henceforth
assume $n\ge1$.

\begin{proof}[Proof of Theorem~\ref{thm:net}]
Start with $c$ the maximum of two and the specified sizes. At each
of at most $n$ steps update $c$ to $\max(c,L^{2^n})$ using
\eqref{eq:labels}. Take $h$ so large that $2n^2/h<\varepsilon/4$.
At the end all sizes outside $S$ have computable bounds. Mix a
small uniform component into each row. The distances are continuous
at these finite sizes, so this restores positivity at cost less
than $\varepsilon/4$ in each distance. The mixing probability need
not be known to compute the size bounds.

For each possible vector of sizes off $S$, apply
Proposition~\ref{prop:sample} to $S$ with $C=\varnothing$ and
$N$ large enough for error less than $\varepsilon/4$. One may use
integer upper bounds for the square roots and $\log M\le M$.
At the resulting sizes take an integer denominator
$Q>\max(\max_v k_v,16\sum_v k_v/\varepsilon)$.
Approximate each positive row $p$ of length $k$ by counts
$1+\lfloor (Q-k)p_i\rfloor$, adding the remaining fewer than $k$
counts to distinct entries. Each positive excess above $Qp_i$
is at most two. The row distance is at most $2k/Q$, so the coupling
bound of Lemma~\ref{lem:labels} changes every distance of the pair
by less than $\varepsilon/4$. Enumerating all pairs of positive
rows on these finite grids and evaluating their reports gives
the asserted list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:promise}]
Start with a pair in case (b). Use Lemma~\ref{lem:labels} as in
the preceding proof with the same $h$. The target distance stays
strictly above $\Delta$. A sufficiently small uniform component
keeps this strict inequality while making every study distance
less than $\delta_j+\varepsilon/2$. This choice can depend on
the unknown target excess.

Now apply Proposition~\ref{prop:keep} to $S$, taking $t$ large
enough that its study error is less than $\varepsilon/2$. These
alphabet bounds are computable without the target excess. We have
obtained a pair at bounded sizes satisfying
\[
            d_j<\delta_j+\varepsilon\quad(1\le j\le m),
                    \qquad d_M>\Delta .
\]
At each size vector in the finite search, ask for such a positive
pair. Return (b) if a witness exists at any size and (a) otherwise.
The test is semialgebraic and decidable by real quantifier elimination.
Because all inequalities in the test are strict relative to the
row simplices, every real witness can be perturbed to a rational
one at those sizes. Thus a witness excludes (a) over either field.
Absence of a witness excludes (b) by the construction.
\end{proof}

This algorithm does not decide exact identification by setting
$\delta_j=\Delta=0$. Even if the sole study is the target itself,
exact agreement forces equality while arbitrarily small changes in
the study may change the target. In that example neither promise
need hold.

\section{Scope of the formal results}\label{sec:lean}

The Lean~4 proofs use Mathlib~\cite{lean,mathlib}. In the finite test
the vertices are in topological order and the levels are numbered from
zero. Thus $r$ is one plus the largest index named in an intervention,
or zero if none is named. The proofs cover all three versions of
Theorem~\ref{thm:finite}, including named interventions. They preserve
the two effects individually and give primitive recursive decisions
under both fairness conventions in Corollary~\ref{cor:effect}. The
bounds on alphabet sizes suffice for witnesses. A decision procedure
may search a larger elementary range.

The product comparison holds over arbitrary real subfields. The
formal reductions include the extraction of an integer solution from
a signed flow and the construction of rational witnesses. For real
models they cover both graph classes of Theorem~\ref{thm:two},
including the case in which the binary parent of $Y$ has ancestors.
The reductions use fixed positions for the two unspecified sizes.
A bounded search recognizes each class in any topological order.
The effect and sign results allow both fairness conventions, with
or without the restrictions on the children of $T$ and the studies.
For rational models the result concerns a binary marginal with two
unspecified roots and unrestricted indegree
(Theorem~\ref{thm:rational}).

The proofs for hidden vertices cover all-level interventions.
The quantitative bounds and algorithms of
Section~\ref{sec:promise} use lists of regimes with interventions only
on vertices of specified size. The proof of real quantifier elimination
includes its computability. For the integer reduction, Cameron Freer's
formalization~\cite{freer} supplies the Diophantine representation
and polynomial normal form. The time bound for a halting computation
is one of the witnesses represented by four squares. If the integer
witnesses have absolute value at most $B$, the computation therefore
halts within $4B^2$ steps of the bounded evaluator. This gives an
alternative to enumerating the integer box.

\paragraph{Use of AI.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted substantially with
mathematical development, literature review, writing, and Lean
formalization under the author's direction.

\end{document}